\documentclass[11pt]{article}
\usepackage[a4paper,top=23mm,bottom=22mm,left=25mm,right=25mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\newif\ifRefutations
\newif\ifEvenHalf
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\Board}{72}
\newcommand{\Half}{36}
\newcommand{\SquareCount}{5184}
\newcommand{\Minimum}{37}
\newcommand{\ColourLow}{18}
\newcommand{\ColourHigh}{18}
\newcommand{\Baseline}{108,680}
\newcommand{\RemovedColour}{34,125}
\newcommand{\RemovedMoment}{16,334}
\newcommand{\RemovedParity}{0}
\newcommand{\Cases}{58,221}

\Refutationstrue
\EvenHalftrue
\newcommand{\ResultSentence}{A checked refutation for every surviving case excludes 36 queens.}
\title{A computer-assisted determination of the queen domination number of the \Board\ by \Board\ board}
\author{Sławomir Dubiel\\Independent researcher, Poland\\
\href{mailto:slawomir.dubiel@gmail.com}{slawomir.dubiel@gmail.com}}
\date{1 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the ordinary domination number of the queen's graph on the
\Board\(\times\)\Board\ board. \ResultSentence\space
We give coordinates for a dominating set and specify the computational
evidence and how to reproduce it.
\end{abstract}

\section{Bounds and result}
Write \(Q_n\) for the graph whose vertices are squares of the
\(n\times n\) chessboard. Two distinct vertices are adjacent when they share
a row, column, or either diagonal. The domination number \(\gamma(Q_n)\) is
the minimum number of vertices meeting all closed neighbourhoods.
The queens may attack each other.

Here \(n=\Board\) and \(k=n/2=\Half\). Weakley's lower bound
\(\gamma(Q_n)\ge (n-1)/2\) gives \(\gamma(Q_n)\ge k\) by integrality.
The construction of Östergård and Weakley yields \(\gamma(Q_n)\le k+1\)
at this order~\cite{weakley,ow}. For an independently checked upper bound
of size \Minimum, Table~\ref{tab:witness} gives coordinates starting at zero
with origin at the lower left. For each of \SquareCount\ squares the
checker tests equality of \(x,y,x+y\), or \(y-x\) with some listed queen.
\ifRefutations
We exclude dominating sets of size \(k\). A set of smaller size could
be enlarged to size \(k\) while preserving coverage.
\else
The witness uses \(k\) queens, so the lower bound is attained.
\fi
In either case, \(\gamma(Q_{\Board})=\Minimum\).

\begin{table}[htbp]
\centering
\small
\begin{tabular}{*{6}{c}}
\hline
$(0,26)$ & $(2,44)$ & $(4,14)$ & $(6,8)$ & $(8,46)$ & $(10,56)$ \\
$(12,30)$ & $(14,68)$ & $(16,6)$ & $(18,52)$ & $(20,70)$ & $(22,16)$ \\
$(24,10)$ & $(26,54)$ & $(28,50)$ & $(30,0)$ & $(32,32)$ & $(34,38)$ \\
$(36,66)$ & $(38,22)$ & $(40,28)$ & $(42,34)$ & $(44,40)$ & $(46,4)$ \\
$(48,62)$ & $(50,12)$ & $(52,60)$ & $(54,20)$ & $(56,2)$ & $(57,69)$ \\
$(58,64)$ & $(60,58)$ & $(62,36)$ & $(64,42)$ & $(66,48)$ & $(68,18)$ \\
$(70,24)$ &  &  &  &  &  \\
\end{tabular}
\caption{A dominating set of \Minimum\ queens.}\label{tab:witness}
\end{table}

\section{Necessary conditions for a half-size set}
\paragraph{Colour balance.}
\ifEvenHalf
Weakley's Theorem~17 excludes monochromatic domination by \(k\) queens
at this order~\cite{weakley}. A bichromatic \(k\)-set on \(Q_{2k}\) cannot
be orthodox: occupying all \(k\) lines of one parity in both orthogonal
families would force all queens to one colour. Neuhaus's Lemma~4.4
bounds the count of each colour between \(n/4-1/2\) and \(n/4+1/2\).
Consequently both colours contain \ColourLow\ queens~\cite{neuhaus}.
\else
Weakley's Theorem~18 gives
\(3(d^2+(k-1)e^2)=k(k^2+2)\) for a monochromatic
half-size set, with \(d,e\) odd and between \(1\) and \(k\).
For \(k=35\), this reduces to \(d^2+34e^2=14315\). Testing the
\(18^2=324\) odd pairs is exhaustive. In fact \(d^2\equiv1\pmod{34}\)
leaves \(d=1,33,35\), requiring \(e^2=421,389,385\), respectively.
None is a square.
The colour-balance bound then forces counts \ColourLow\ and
\ColourHigh, up to exchange~\cite{weakley,neuhaus}.
\fi

\paragraph{Frames and deficits.}
The outermost empty lines \(a,b\) and \(c,d\) determine a frame.
Every line exterior to it is occupied. In family \(i\in\{R,C,T,S\}\)
let \(d_i\) be \(k\) minus the number of occupied lines.
There are \(2(k+d_R)+2(k+d_C)-4\) perimeter squares with both
orthogonal lines empty. Each of the \(2k-d_T-d_S\) occupied diagonals
can cover at most two of these squares, so
\(d_R+d_C+d_T+d_S\le2\).
Taking the appropriate side pair and separating colours gives
Chan's side capacities and margin filters~\cite{chan}.
The only additional diagonal hits of a single line on that side pair
come from the diagonals between corners of a square frame.

\ifEvenHalf
\paragraph{Mixed moment.}
For doubled centred coordinates of the queens, the even-\(k\) identity of
Howe et al.\ is \(k\sum_i x_i y_i=(4k-3)(\sum_i x_i)(\sum_i y_i)\).
The margins fix occupied exterior coordinates in each axis. The specified
line deficit fixes the number of distinct interior coordinates, with
repetitions allowed. In each axis, taking the smallest or largest
available interior coordinates and allocating repetitions to an extreme
bounds the sum of coordinates. Let \(M_x,M_y\) bound the absolute sums
from below. Taking the largest squared coordinates bounds the sum of
squares above by \(U_x,U_y\). Cauchy--Schwarz requires
\([(4k-3)M_xM_y]^2\le k^2 U_x U_y\). We discard a key only when the exact
integer comparison contradicts this inequality~\cite{howe}.
\fi

\paragraph{Parity subgrids.}
Partition the empty rows and columns by parity. A product with \(r,c\ge2\)
has \(2r+2c-4\) exterior points of one colour, with at most two hits from
each diagonal of that colour. A product with \(r=1\) or \(c=1\) requires
one hit per point and each diagonal contributes at most one. Empty
products have demand zero. If \(A,B\) count queens in even rows and
columns and \(z_0\) counts even colour, the even-even count must satisfy
\(2E=z_0-k+A+B\). The four numbers \(E,A-E,B-E,k-A-B+E\) must
be nonnegative integers. Each orthogonal count is bounded from below by
the number of its occupied lines and from above by that number plus the
applicable deficit. The parity filter asks whether any \emph{single}
profile satisfies all of these conditions and the side capacities.

\section{Enumeration, encoding and proof obligations}
The case key is the tuple of four margins, the four deficits, the
number of queens of colour zero, and two bits for occupied corner
diagonals when the frame is square. The actual placement determines its
key. The generator enumerates all feasible marginal counts and all
flag settings and retains the least full key under the eight board
isometries. Reflections can interchange colours and the two families of
diagonals. Within one case only its stabilizer acts on the occupied
row and column vectors. This construction gives each orbit a retained
representative, whether or not its placement has any symmetry.

The solver uses one variable for each candidate queen and line variables
for both orthogonal and diagonal families. Each line is equivalent to
the disjunction of its queen variables. Coverage, the frame, def\-icits,
colours and corner bits are imposed together. At least one family has
zero deficit. Exactly \(k\) occupied lines and at most one queen on each
line in that family fix the cardinality. The detailed frame and
waste-bound implementation and same-board controls are documented with
the frozen sources. The related Q66 implementation and its audit are
available at \href{https://doi.org/10.5281/zenodo.24689170}{Zenodo 24689170}.
We use the line-occupancy style of Rostami and Bright~\cite{rb}.

\paragraph{Case counts and controls.}
The baseline has \Baseline\ canonical keys. The colour rule removes
\RemovedColour, the mixed-moment rule removes \RemovedMoment, and
the parity-subgrid rule removes \RemovedParity. The counts attribute
each exclusion to its first successful filter. Both implementations
produced the same ordered list of \Cases\ retained keys. A separate
integer enumeration checked the encoder's colour-dependent interval
and waste bounds for all these keys. Appendix~\ref{app:profile} states the full parity test. Appendix~\ref{sec:waste} derives the encoder clauses and their interaction.

\ifRefutations
\paragraph{Certificate checking.}
The campaign recorded a checked refutation for every one of the 58,221 retained cases. The proof checker accepted each archived DRAT certificate against that case's encoded CNF. A separate reconstruction and replay also accepted all 58,221 certificates. The replay rebuilt each CNF from its key, seed and preset, compared its SHA-256, and checked the corresponding DRAT proof. Its report and per-case receipts are included in the companion reproducibility bundle. Since the partition is exhaustive, the checked campaign refutations exclude all size-36 dominating sets.
\else
\paragraph{Witness verification.}
A separate replay rechecked the coordinates for the witnessed
size-\(k\) placement on the full board and reconstructed its branch key.
\fi
The evidence ZIP contains the terminal record, the ordered case manifest, the production proof files and logs, and the frozen implementation. The separate replay report records the additional end-to-end verification. The input archives
and records are identified by their SHA-256 checksums. See
\texttt{README.txt} in the proof package for the reproduction command.
OpenAI Codex assisted with source research, implementation and drafting.

\paragraph{Measurements.}
The campaign ran on an Apple M3 Max with 14 CPU cores and 38.65 GB of physical RAM under macOS 26.6.2 ARM64. The interval from the beginning of the first persisted checked attempt to the end of the last was 2 h 37 min 51 s, using recorded finish times and per-attempt durations. The service recorded 2 h 37 min 53 s of active campaign time. Per-attempt peak RSS had a median of 25.33 MB and a maximum of 333.17 MB across the 58,221 retained proof records. The uncompressed DRAT payload was 68.07 GB (archive 27.13 GB). The archived implementation was commit \texttt{15d0ad178789}. CaDiCaL 3.1.0 (\texttt{e4d9bd9}) was the solver. The checker was \texttt{drat-trim} (\texttt{2e3b2dc}).

\paragraph{Reproduction and evidence scope.}
The ledger, ordered case list, proof files, tool provenance, replay receipts
and SHA-256 transfer manifest identify this computation. The frozen sources
can rebuild the encoder and regenerate every CNF using the branch's
recorded parameters. The \texttt{replay.py} program and package instructions
document the end-to-end command. The first run leaves a receipt for each
checked case, and the same receipts support resumption for the same
case list and tool hashes. Starting in a fresh directory repeats every check.
Supporting data DOI \href{https://doi.org/10.5281/zenodo.24715301}{10.5281/zenodo.24715301}. The companion archive and its exact SHA-256 are listed in \texttt{SHA256SUMS.txt}. Reproducibility records for earlier sizes are available at \href{https://doi.org/10.5281/zenodo.24707692}{Q68} and \href{https://doi.org/10.5281/zenodo.24707719}{Q70}.

For a reproducible check of the upper bound, parse the coordinates in
Table~\ref{tab:witness} and for every \((x,y)\in [0,71]^2\), verify
that at least one pair \((u,v)\) has
\(x=u\), \(y=v\), \(x+y=u+v\), or \(y-x=v-u\).
The corresponding constructor and check are in the frozen source.

\newpage
\appendix
\section{The full parity-profile test}\label{app:profile}
Let \(k=36\) and \(n=2k=72\). Write \(a,b\) for the extreme empty columns
and \(c,d\) for the extreme empty rows. Put \(w=b-a,\ h=d-c\).
Write \([t]_2\) for reduction modulo two and \(\oplus\) for addition
modulo two. The colour of a square is \([x+y]_2\).
The independent enumerator uses the following necessary conditions.
One common set of counts must satisfy all of them. Appendix~\ref{sec:waste}
specifies the production relaxation. Both produce the same case lists on \(Q_{72}\).

\subhead{Empty lines.}
Let \(r_i,c_i\) count empty rows and columns of parity \(i\).
For an interval \(J=[u,v]\), let \(p_i(J)\) count its indices of
parity \(i\) and \(b_i(J)\) its two endpoints of that parity. Then
\begin{align*}
 r_0+r_1&=k+d_R, & c_0+c_1&=k+d_C,\\
 \max\{1,b_i([c,d])\}&\le r_i\le p_i([c,d]),&
 \max\{1,b_i([a,b])\}&\le c_i\le p_i([a,b]).
\end{align*}
Both endpoints are empty and all empty lines lie in their interval.
The lower bound one uses Weakley's Lemma~6 for a bichromatic placement.

\subhead{Diagonal counts.}
Let \(z_0+z_1=k\), with \(z_0=z_1=18\). For \(i=0,1\)
let \(t_i,s_i\) be the numbers of occupied difference and sum
diagonals of colour \(i\). Put \(L_i=t_i+s_i\). Require
\[
 1\le t_i,s_i\le z_i,\qquad
 t_0+t_1=k-d_T,\qquad s_0+s_1=k-d_S,\qquad L_i\ge\delta_i .
\]
Here \(\delta_i\) counts occupied diagonals joining opposite corners of
a square frame that have colour \(i\), and is zero for a nonsquare.
A queen lies on one diagonal of each family, and every occupied
diagonal contains at least one queen of its colour.

\subhead{Frame capacities.}
The numbers of squares needing diagonal coverage on the vertical and
horizontal sides, counted separately, are
\[
 V_i=r_{i\oplus[a]_2}+r_{i\oplus[b]_2},\qquad
 H_i=c_{i\oplus[c]_2}+c_{i\oplus[d]_2}.
\]
Let \(\kappa_i\) count the four corners of colour \(i\).
For each colour require
\begin{align*}
 V_i+H_i-\kappa_i&\le 2L_i,\\
 V_i&\le L_i+\delta_i &&(w\ge h),\\
 H_i&\le L_i+\delta_i &&(h\ge w).
\end{align*}
Each diagonal meets the perimeter at most twice. For \(w>h\) it meets
at most one vertical side. At equality only a corner-to-corner diagonal
can meet both vertical sides. Exchanging the axes proves the last
inequality. Subtracting \(\kappa_i\) counts each corner once.

\newpage
\subhead{Products of empty lines.}
For \(i,j\in\{0,1\}\) let \(r=r_i,\ c'=c_j,\ L=L_{i\oplus j}\).
The additional perimeter condition, including degenerate rectangles, is
\[
 L\ \ge\
 \begin{cases}
 0,&rc'=0,\\
 \max(r,c'),&\min(r,c')=1,\\
 r+c'-2,&\min(r,c')\ge2.
 \end{cases}
\]
When both counts exceed one, the Cartesian product has \(2r+2c'-4\)
perimeter points. A diagonal meets their bounding rectangle in at most
two boundary points. For a single row or column it meets the line once.
The argument allows gaps between lines of the same parity.

\subhead{Queen multiplicities.}
Let \(A,B\) be the numbers of queens on even rows and even columns.
The even occupied lines must each contain a queen, and all extra
occurrences in a family sum to its deficit. Thus
\[
 k-r_0\le A\le k-r_0+d_R,\qquad
 k-c_0\le B\le k-c_0+d_C .
\]
The four counts for (even,even), (even,odd), (odd,even), (odd,odd)
row/column parities are respectively
\[
 u,\quad A-u,\quad B-u,\quad k-A-B+u,\qquad
 2u=z_0-k+A+B .
\]
All four must be nonnegative integers. The identity follows by adding the
even--even and odd--odd entries, whose sum is \(z_0\). The filter rejects
a case only when no common integer profile exists. Every actual placement
supplies one profile satisfying all inequalities, so the filter preserves
every actual placement.

\section{Completeness of the generator}
\subhead{Geometric domain.}
Any placement of \(k\) queens on \(2k\) rows and columns leaves at
least \(k\) rows and \(k\) columns empty. Each family has two distinct
extreme empty lines. The four margins
\((m_l,m_r,m_b,m_t)=(a,n-1-b,c,n-1-d)\) are therefore uniquely
defined. They are nonnegative, and
\[
 m_l+m_r\le k-d_C,\qquad m_b+m_t\le k-d_R .
\]
Each exterior line must be occupied. Every deficit is an integer in
\([0,k-1]\); summing the full perimeter capacity gives
\(\sum d_i\le2\). The generator loops over these margin and deficit
ranges, every \(z_0\in[0,k]\), and all four corner masks in a square
(or the sole zero mask in a nonsquare). Thus the parameters of every
placement occur before geometric filters and symmetry selection.

\subhead{Shape filters.}
Summing the two vertical inequalities gives \(2d_R+d_T+d_S\le
2\mathbf1_{w=h}\) when \(w\ge h\); the horizontal analogue replaces
\(d_R\) by \(d_C\). For \(w>h\), Chan's Lemma~4.1 gives
\(m_l,m_r\le\lfloor h/2\rfloor,\ \sum m_i\le k\) and for
\(1\le j\le\max(m_l,m_r)\),
\[
 \max(0,m_l-j+1)+\max(0,m_r-j+1)\le h+1-2j .
\]
For each positive \(m\in\{m_b,m_t\}\) it also gives \(2m\le w\)
and \(w\le2h+2\). Apply these statements after transposition when
\(h>w\). For odd \(k\), Chan's Lemmas~4.2--4.4 exclude an odd longer
side in a nonsquare, \(w>h\) with \(w\) even, \(h\) odd and \(d_C=2\),
and an odd-sided square with sole deficit \(d_R=1\) or \(d_C=1\).
These lemmas apply to ordinary domination~\cite{chan}.

\newpage
\subhead{Remaining gap test.}
For one family let \(s\) be the span of its extreme empty lines and
\(m\) its largest odd gap. If \(s\) is odd then \(m=s\). For even
\(s\), Lemma~6 supplies an interior empty line of the opposite parity.
Its farther endpoint is at least \(s/2\) away. Therefore \(m\) lies
between the least odd integer at least \(s/2\) and \(s-1\).
Write \(m_R,m_C\) for the actual maxima. When \(m_C>m_R\),
Corollary~9 requires \(2\min z_i\ge k+d_R\), and when \(m_R>m_C\)
it requires \(2\min z_i\ge k+d_C\). When the maxima agree, Lemma~10
and Corollary~9 require
\[
 2\min z_i\ge k+d_R-\eta(h),\qquad
 2\min z_i\ge k+d_C-\eta(w),\qquad
 \eta(s)=\begin{cases}1&s\text{ odd},\\2&s\text{ even}.\end{cases}
\]
The generator retains a key if at least one admissible comparison
passes these bounds. The actual maxima supply such a comparison for a
true placement. The even-\(k\) mixed-moment comparison is detailed below.

\subhead{Exact mixed-moment reduction for the even half-size.}
For each axis write \(\xi_i=2i-(n-1)\) for the doubled centred
coordinate. Let \(E\) be the exterior lines, \(I\) the admissible
interior lines strictly between the two empty endpoints, and \(d\) the
deficit of that axis. For any actual placement the occupied distinct
lines consist of \(E\) and a subset \(J\subseteq I\) of size
\(r=k-d-|E|\). If \(e_i\) is the multiplicity in excess of one on an
occupied line, then \(\sum e_i=d\). Therefore the coordinate sum is
\[
 S=\sum_{i\in E}\xi_i+\sum_{i\in J}\xi_i
             +\sum_{i\in E\cup J}e_i\xi_i.
\]
To minimize \(S\), choose the \(r\) least interior coordinates
and give the \(d\) extra occurrences to the least chosen or exterior
coordinate. This cannot increase any of the three terms. The analogous
greatest choice maximizes \(S\). If the resulting interval is
\([S_-,S_+]\), set \(M=\max(0,S_-,-S_+)\). For the sum of squares choose
the \(r\) largest interior squared coordinates, add the exterior squared
coordinates, and allocate the \(d\) extra occurrences to the largest
square among these selected lines. This gives an upper bound \(U\).
The available degrees of freedom in these extrema only relax the
placement constraints. Empty sums are zero and the repetitions can
always be assigned to an occupied line for a feasible key.

Theorem~4.1 of Howe et al.~\cite{howe} and Cauchy--Schwarz give
\[
 (4k-3)^2 M_x^2 M_y^2
 \le (4k-3)^2 S_x^2 S_y^2
 = k^2\left(\sum_i x_i y_i\right)^2
 \le k^2 U_x U_y.
\]
The implementation uses exact 128-bit integer arithmetic. It rejects
only on strict violation. The sign changes from reflections and the
interchange of axes leave this inequality invariant. All profiles
surviving the previous colour filter supply extrema of this form.

\subhead{Orbit coverage and disjointness.}
Let \(K(P)\) be the ten entries of a placement \(P\). Under every
board isometry \(g\), direct transformation of the line families and
corner bits gives \(K(gP)=gK(P)\). Every orbit therefore has a
placement realizing its least whole key. Comparing the margin prefix
first is exact: once that prefix is least, precisely its stabilizer
can change the suffix without increasing the prefix. A case with the
least full key is retained once. Distinct retained keys consequently
represent disjoint classes of placements up to symmetry. A tie in the
row/column occupancy vector leaves at least one placement. The shape,
gap and shared-profile tests above retain the key of every genuine
placement in its admissible orientation.

\subhead{Extension to the actual CNF.}
Assign every square and line its value in a genuine placement realizing
the canonical key. Frame boundary lines are empty and all exterior
rows and columns are occupied, so coverage of the closed frame implies
coverage of the board. A zero-deficit family has exactly one queen on
each occupied line. Exact line cardinalities and the colour quota
therefore hold. The auxiliary cardinality counters can take their true
partial counts. Choose, within the stabilizer of the full key, a placement
minimizing the row/column occupancy vector. It obeys the lexicographic
clauses without requiring a symmetric placement.

Appendix~\ref{sec:waste} derives the encoder's waste clauses, their
cardinality bounds and their interaction with zero-waste pruning. Thus a
genuine set would extend to a satisfying assignment of at least one
retained CNF. Refuting all of those CNFs would exclude 36 queens.

\section{Exact waste constraints in the SAT encoder}\label{sec:waste}
Let \(F\) be the perimeter, \(V\) the two vertical sides when \(w\ge h\),
and \(H\) the two horizontal sides when \(h\ge w\). Each set contains
each of its squares once. Fix an applicable \(X\in\{F,V,H\}\) and
a colour \(q\). Let \(X_q\) denote its squares of that colour.
For a geometric diagonal \(\ell\) of colour \(q\) in either family,
let \(D_\ell\) be its Boolean occupancy, and set
\[
 b_X=\begin{cases}2&X=F,\\1&X=V,H,\end{cases}\qquad
 m_X(\ell)=|\ell\cap X|,\qquad h_X(\ell)=\max(0,b_X-m_X(\ell)).
\]
On an applicable side pair \(m_X=2\) occurs precisely for a
corner-to-corner diagonal of a square frame. Thus the sum of available
capacities \(\max(b_X,m_X(\ell))D_\ell\) is \(2L_q\) for \(F\) and
\(L_q+\delta_q\) for either side pair.

For \(p\in X_q\), let \(O_p\) express that its row or column is occupied.
On a vertical side this is row occupancy, on a horizontal side it is
column occupancy, and at a corner \(O_p=0\). Let \(T_p,S_p\) be the
two diagonal occupancies through \(p\). Put \(N_q(X)=\sum_{p\in X_q}(1-O_p)\).
The covering clauses require \(O_p\lor T_p\lor S_p\), so
\[
 T_p+S_p-(1-O_p)=O_pT_p+O_pS_p+(1-O_p)T_pS_p .
\]
Indeed \(O_p=1\) leaves \(T_p+S_p\) on both sides. When \(O_p=0\),
coverage gives \(T_p+S_p\in\{1,2\}\), and the double hit contributes
exactly one in the latter case. Counting the same diagonal incidences by
line and by square gives \(\sum_\ell m_X(\ell)D_\ell=\sum_{p\in X_q}(T_p+S_p)\).
Thus unused capacity equals the following sum term for term:
\begin{align}
 W_{Xq}
 &= b_X L_q+\mathbf{1}_{X\ne F}\delta_q-N_q(X) \notag\\
 &=\sum_{\ell}h_X(\ell)D_\ell
   +\sum_{p\in X_q}\bigl(O_pT_p+O_pS_p+(1-O_p)T_pS_p\bigr).
 \label{eq:waste}
\end{align}
Every term on the right is nonnegative. This refines the frame waste
accounting of Chan~\cite{chan}.

\subhead{Computation of the bounds.}
Start with the endpoint, diagonal and frame inequalities of
Appendix~\ref{app:profile}, before the product and multiplicity tests.
In the production profile set \(\mathcal P'\), the colour-one perimeter
test is \(H_1-V_1+\kappa_1\le 2L_1\). The geometric test is
\(H_1+V_1-\kappa_1\le 2L_1\). All corners require diagonal coverage, so
\(V_1\ge\kappa_1\) and every geometric profile is in \(\mathcal P'\).
The archived encoder sets
\[
 U_{Xq}=\max_{P\in\mathcal P'}
 \begin{cases}
 2L_q-V_q-H_q+\kappa_q,& X=F,\\
 L_q+\delta_q-V_q,& X=V,\\
 L_q+\delta_q-H_q,& X=H.
 \end{cases}
\]
For each \(j\in\{r_0,c_0,t_0,s_0\}\) it also constrains the corresponding
line count to the extrema of \(j\) over \(\mathcal P'\). These are empty
even orthogonal lines or occupied colour-zero diagonals. With \(r_0,t_0,s_0\)
fixed, the constraints give an integer interval for \(c_0\) with affine
objectives, so its endpoints suffice. Direct enumeration reproduced every range and cap for the 108,680 baseline and 58,221 retained keys. The baseline contains 8,925,173 geometric profiles and 11,140,995 relaxed profiles, with a widening on 23,637 keys. On the retained list, the counts are 8,485,062 and 10,629,033, with a widening on 17,955 keys. All geometric profiles are included. Profiles are integer assignments of aggregate line counts.

\newpage
\subhead{Boolean clauses and pruning.}
For a positive cap \(U_{Xq}\), make a list with \(h_X(\ell)\)
occurrences of \(D_\ell\) for each diagonal. For each eligible square
append separate auxiliary literals \(u,v,w'\) for the last three events
in~\eqref{eq:waste}, respectively, through
\[
 (\neg O_p\lor\neg T_p\lor u),\quad
 (\neg O_p\lor\neg S_p\lor v),\quad
 (O_p\lor\neg T_p\lor\neg S_p\lor w').
\]
The list sum must be at most \(U_{Xq}\). Each true event forces its
own literal. Conversely, assigning each auxiliary literal its event's
truth value gives exactly \(W_{Xq}\). The one-way implications and the
upper bound preserve every true placement. A coefficient of two
contributes two occurrences of the same Boolean literal.

When \(U_{Xq}=0\), each event is forbidden by the corresponding clause
with its auxiliary literal removed. An occupied diagonal with
\(m_X(\ell)<b_X\) would make the positive summand \(h_X(\ell)D_\ell\)
nonzero. The encoder excludes that diagonal and every queen square on it
before creating support lists. It also omits queen squares on the empty
frame lines or on a corner diagonal fixed absent by its mask. If there is
no supporter on a line, its equivalence clause forces its occupancy
literal false. At a corner the terms involving \(O_p\) vanish.

A point on an applicable side pair with zero waste for its colour
already has all three point events forbidden by that side. When
building the full-perimeter sum, the encoder omits these point events
for that point. They are zero in every possible placement. The
line-capacity term \(h_F(\ell)D_\ell\) is still counted. Otherwise each
event on the full perimeter occurs once. This justifies the interaction
of zero side waste and full-perimeter bounds.

\subhead{Cardinality encodings.}
For a Boolean list of length \(m\), complementing its literals sends
a cardinality interval \([l,h]\) to \([m-h,m-l]\). An upper bound zero
uses units. An upper bound one uses pairwise exclusions or a sequential
prefix counter. In the general tree counter, an output \(Y_j\) represents
at least \(j\) true inputs in a subtree. At a merge the clauses encode
\(A_i\land B_j\Rightarrow Y_{i+j}\) for positive represented sums,
taking \(A_0=B_0=1\). When a lower bound is needed, they also encode
\(Y_{i+j+1}\Rightarrow A_{i+1}\lor B_{j+1}\), with out-of-range
child counts false. Thresholds beyond the requested upper bound plus one
can be truncated. Setting counters to the actual subtree thresholds
satisfies all clauses, including repeated and signed occurrences.
Fixing the lower and upper root thresholds imposes the desired interval.
The stabilizer clauses compare Boolean row/column occupancies in order,
enforcing \(a_i\le b_i\) when all earlier entries agree. Their prefix
variables can take the truth values of those earlier equalities.

\end{document}